\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[a4paper,textwidth=154mm,textheight=243mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Beyond Preissmann-Montgomery: Exact Logarithmic Norm Gap and Cube-Root Correction for the Finite Skew Hilbert Matrix},pdfauthor={Kevin Cui},pdflang={en-US}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\fontsize{16}{20}\selectfont
  \@title\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\sinc}{\operatorname{sinc}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\title[The finite skew Hilbert matrix]{Beyond Preissmann--Montgomery: Exact Logarithmic Norm Gap and Cube-Root Correction for the Finite Skew Hilbert Matrix}
\author{Kevin Cui}
\date{}
\begin{document}

\begin{abstract}
Preissmann and Montgomery conjectured that the spectral norm deficit
$\pi-\|T_N\|$ of the $N\times N$ skew Hilbert matrix $T_N$ (with
entries $1/(j-k)$ off the diagonal and zero on the diagonal) decays
asymptotically as $c(\log N)/N$, leaving both the leading constant $c$
and the subleading behavior open. We prove that $c=2/\pi$ and go
beyond leading order to isolate a strictly positive cube-root
correction:
$\pi-\|T_N\|=(2/\pi)(\log N)/N+\Theta((\log N)^{1/3}/N)$,
with explicit asymptotic lower and upper bounds
$3-e^{5/3}/\sqrt{2\pi}\approx 0.8878$ and $3\pi^{2/3}\approx 6.4351$
on the normalized correction
$(N(\pi-\|T_N\|)-(2/\pi)\log N)/(\log N/(2\pi))^{1/3}$.
In a short self-contained proof, a unitary logarithmic diagonalization
of the finite Hilbert transform paired with a downward contour shift
controls the low-frequency spectral mass for the lower bound, while a
frequency-localized cosine modulated by a Gaussian yields the reverse
bound. We also give an elementary finite-difference propagation proof
with explicit constants for every $N\ge 16$---formally verified
end-to-end in Lean~4 without custom axioms (covering only those
finite-size bounds)---and an exact integer-certified disproof of
complete monotonicity for the gap sequence on row $N+d=131\,072$,
despite all $64\,620$ signed differences through $N+d\le 360$ being
positive.
\end{abstract}
\maketitle

\section{The spectral gap}
How fast does the Euclidean spectral norm of the finite skew Hilbert
matrix approach its infinite limit $\pi$? Preissmann and,
independently, Montgomery conjectured that the norm deficit
$\pi-\norm{T_N}$ decays asymptotically as $c(\log N)/N$ for a positive
constant $c$ \cite[p.~201, (4)]{PL}, while only bounds of orders
$1/N$ and $(\log N)/N$ were previously known (see also \cite{MO}).
Here we establish the exact leading constant $c=2/\pi$ and go beyond
leading order to prove that the difference from $(2/\pi)(\log N)/N$ is
strictly positive for all sufficiently large $N$ and has exact order
$(\log N)^{1/3}/N$.

Formally, for $0\le j,k<N$ put $T_N(j,k)=1/(j-k)$ when $j\ne k$ and
$T_N(j,j)=0$, using the Euclidean operator norm on $\C^N$ and natural
logarithms.
\begin{theorem}\label{result}
Writing $m=\log N/(2\pi)$ and $r=m^{1/3}$, one has
\[
 3-\frac{\e^{5/3}}{\sqrt{2\pi}}\ \le\
 \liminf_{N\to\infty}\frac{N(\pi-\norm{T_N})-4m}{r}
 \ \le\ \limsup_{N\to\infty}\frac{N(\pi-\norm{T_N})-4m}{r}
 \ \le\ 3\pi^{2/3}.
\]
The outer constants are approximately $0.8878$ and $6.4351$.
In particular
\[
 \pi-\norm{T_N}=\frac2\pi\frac{\log N}{N}
                    +\Theta\left(\frac{(\log N)^{1/3}}{N}\right).
\]
\end{theorem}
The theorem determines $c=2/\pi$. Its outer constants bound the
lower and upper limits of the normalized correction. We do not
identify a limit for that correction here. Contemporaneously,
Chen~\cite{Chen} independently established and formalized in Lean
the leading asymptotic $\pi-\norm{T_N}\sim(2/\pi)(\log N)/N$.
Beyond the leading term, Theorem~\ref{result} isolates the
strictly positive cube-root correction $\Theta((\log N)^{1/3}/N)$,
and Section~\ref{sec:future} also records an exact integer-certified
disproof of complete monotonicity for the gap sequence.
Section~\ref{sec:elementary} gives a separate elementary argument
for the order of the gap, with explicit constants for $N\ge16$.
Only those finite-size estimates are covered by the accompanying
Lean proof.

\section{Two frequencies}
Use $\widehat f(t)=(2\pi)^{-1/2}\int f(x)\e^{-itx}\dd x$.
For a unit complex vector $c$ let $f=\sqrt N c_j$ on the cell
$[j/N,(j+1)/N)$ and zero elsewhere. Put
\[
 p_c(t)=\frac1{\sqrt{2\pi N}}\sum_{j=0}^{N-1}c_j\e^{-ijt/N},\quad
 A=4m,\qquad D(c)=\int_0^{2\pi N}t|p_c(t)|^2\dd t .
\]
Direct integration of exponentials gives
$\int_0^{2\pi N}|p_c|^2=1$ and $D(c)=N(\pi-c^*iT_Nc)$.
Since $iT_N$ has opposite eigenvalue pairs,
$\min D=N(\pi-\norm{T_N})$. The Fourier relation is
\begin{equation}\label{cells}
 \widehat f(t)=p_c(t)\e^{-it/(2N)}\sinc(t/(2N)),\qquad
 \sinc x=\sin(x)/x.
\end{equation}
For the negative Fourier mass $q(f)=\int_{-\infty}^0|\widehat f(t)|^2\dd t$,
periodicity in \eqref{cells} yields
\begin{equation}\label{rough}
 q(f)\le C D(c)/N .
\end{equation}
Indeed $\sum_{l\ge1}\sinc^2(\theta/2-\pi l)\le C\theta$
for $0\le\theta\le2\pi$. On $[0,\pi]$ this follows by bounding
each term by $C\theta^2/l^2$. On $[\pi,2\pi]$ the first term is
at most one and the remaining series is bounded.

For $f\in L^2(\R)$ supported on $[0,1]$, use the classical
diagonalization of the finite Hilbert transform, as in
\cite[Proposition~3.1]{RU}, with a rescaled logarithmic variable.
For the relation to finite sections see also \cite{Costabel}.
Put
\[
 x(s)=(1+\e^{-s})^{-1},\quad p(s)=x'(s)=\frac1{4\cosh^2(s/2)},\quad
 g(s)=\sqrt{p(s)}f(x(s)),\qquad G=\widehat g.
\]
This is a unitary change, and
\begin{equation}\label{q}
 q(f)=\int_\R\frac{|G(\eta)|^2}{1+\e^{2\pi\eta}}\dd\eta.
\end{equation}
First take $f\in C_c^\infty(0,1)$. The sign multiplier has kernel
$i/(\pi(x-y))$ in principal value. Its compression in the new variable
is convolution with $i/(2\pi\sinh(s/2))$, since
\[
 \frac{\sqrt{p(s)p(u)}}{x(s)-x(u)}
     =\frac{1}{2\sinh((s-u)/2)}.
\]
A cutoff $|x-y|>\epsilon$ removes lengths
$\epsilon/p(s)+O_s(\epsilon^2)$ on either side of $s$.
Their ratio tends to one, so replacing the cutoff by a symmetric
one changes the singular integral by $o(1)$. Expanding the kernel
in exponentials gives the multiplier
\[
 \frac1\pi\int_0^\infty\frac{\sin(\eta s)}{\sinh(s/2)}\dd s
 =\frac{2\eta}{\pi}\sum_{l\ge0}
        \frac1{(l+1/2)^2+\eta^2}
 =\tanh(\pi\eta),
\]
where the last equality follows by logarithmic differentiation of
the product for $\cosh(\pi\eta)$. Both multipliers are bounded.
Density and unitarity extend the identity to $L^2(0,1)$. Subtracting
the sign multiplier from one and dividing by two gives \eqref{q}.

\section{A bound on the low-frequency density}
Choose a minimizing unit vector $c$ for each $N$. If $D(c)>2A$,
then $(D(c)-A)/r>4r^2$. It therefore suffices to work along
any subsequence on which $D(c)\le2A$.
Put $m_0=m-2\log m$. By \eqref{rough} and \eqref{q},
\[
 \int_{\eta<m_0}|G(\eta)|^2\dd\eta
 \le C m N^{-1}(1+\e^{2\pi m_0})=O(m^{-10}).
\]
Define the unit test function
$\psi_t(s)=\e^{it(x(s)-1/2)}/(2\cosh(s/2))$. Then
$\sqrt{2\pi}|\widehat f(t)|=|\langle g,\psi_t\rangle|$.
Splitting at $m_0$ and using Cauchy--Schwarz gives
\begin{equation}\label{split}
 \sqrt{2\pi}|\widehat f(t)|\le
 O(m^{-5})+\left(\int_{m_0}^\infty|\widehat{\psi_t}(\eta)|^2\dd\eta\right)^{1/2}.
\end{equation}
Take $w=1/r$. A downward shift followed by Plancherel bounds the
integral on the right by
\begin{equation}\label{line}
 \e^{-2wm_0}\int_\R|\psi_t(s-iw)|^2\dd s
 =\e^{-2wm_0+2tM_w}\int_\R
       \frac{\e^{-2t(M_w-J_w(s))}}{2(\cosh s+\cos w)}\dd s ,
\end{equation}
where $J_w(s)=\sin w/(2(\cosh s+\cos w))$ and
$M_w=J_w(0)=\tfrac12\tan(w/2)$.
Indeed the Fourier transform of $\psi_t(\cdot-iw)$ equals
$\e^{w\eta}\widehat{\psi_t}(\eta)$. The denominator has no zero
in the strip for large $r$, and the vertical contour edges vanish
by exponential decay in $|\Re s|$ for each fixed $t,\eta$.

Write $t=A+rz\ge0$ with $z\le3$. Since $m=r^3$ and
$M_w=w/4+w^3/48+O(w^5)$, the exponent in \eqref{line} is
\[
 -2wm_0+2tM_w=\frac16+\frac{12\log r}{r}
                  +O(r^{-2})+2rM_w z .
\]
Here $2rM_w\ge 1/2$ and $2rM_w\to1/2$. Thus the exponential
is at most $C\e^{z/2}$, uniformly even on the moving left tail,
and tends to $\e^{z/2+1/6}$ for fixed $z$.
Also $M_w-J_w(s)\ge c w\min(s^2,1)$ by subtraction.
For $t\ge A/2$ the integral in \eqref{line} is $O(1/r)$.
At fixed $z$, multiplying that integral by $r$ and substituting
$s=u/r$ gives the limit
\[
 \frac14\int_\R \e^{-u^2/2}\dd u=\frac{\sqrt{2\pi}}4,
\]
by the Gaussian bound on $|s|\le1$ and exponentially small tails.
For $t<A/2$ the factor $r$ is absorbed by $\e^{z/4}$
since $z<-2r^2$.

The cell factor in \eqref{cells} is uniformly $1+o(1)$ in modulus here.
Define $\rho_N(z)=r|p_c(A+rz)|^2$ on $0\le A+rz\le2\pi N$
and set it to zero elsewhere. This is a probability density.
By \eqref{split},
\[
 \limsup_{N\to\infty}\rho_N(z)\le
             \frac{\e^{z/2+1/6}}{4\sqrt{2\pi}}
 \qquad(z\le3).
\]
The contribution from the second term in \eqref{split}, after squaring
and scaling, is bounded by $C\e^{z/4}$. The first term contributes
$O(rm^{-10}(1+r^4))=o(1)$ in the weighted integral with weight
$3-z$ on $[-4r^2,3]$. Weighted Cauchy--Schwarz makes the
cross term $o(1)$. We can therefore apply the integrable
majorant to the remaining squared term. Integrating
$z\ge 3-(3-z)_+$ against $\rho_N$ gives
\[
 \liminf\frac{D(c)-A}{r}
 \ge 3-\frac1{4\sqrt{2\pi}}\int_{-\infty}^3(3-z)\e^{z/2+1/6}\dd z
 =3-\frac{\e^{5/3}}{\sqrt{2\pi}} .
\]

\section{A single cosine gives the reverse inequality}
Fix $L>0$ and let $h$ be the inverse Fourier transform of
\[
 H(v)=\sqrt{2/L}\cos(\pi v/L)\one_{[-L/2,L/2]}(v).
\]
Then $h$ is real, $\norm h_2=1$, $\norm{u h(u)}_2^2=\pi^2/L^2$
by Plancherel and the zero boundary values, and $h'\in L^2$.
Take $g(s)=c_r\sqrt r\, h(rs)\e^{-s^2}\e^{i(m+Lr/2)s}$, where the
positive normalization $c_r\to1$ makes $g$ a unit vector. Define $f$
by the inverse logarithmic coordinate change and extend by zero.
Before multiplication by the Gaussian the spectrum starts at $m$.
Thus
\[
 q(f)\le\norm{\e^{-\pi\eta}G(\eta)}_2^2=O(\e^{-2\pi m})=O(1/N).
\]
Indeed the exponential weight factors through convolution and the
weighted Fourier transform of $\e^{-s^2}$ is in $L^1$. Apply Young's
inequality. The Gaussian also gives vanishing endpoint traces and
$\norm{f'}_2=O(m)$ because $1/p=2+2\cosh s$, $p'/p$ is bounded and
the Gaussian absorbs every fixed power of $\e^{|s|}$.

Plancherel and the reality of the envelope give the signed first moment
\begin{align*}
 \int_\R t|\widehat f(t)|^2\dd t
 &=\Im\int_\R\overline f(x)f'(x)\dd x\\
 &=(m+Lr/2)\int_\R(2+2\cosh s)|g(s)|^2\dd s\\
 &=4m+r(2L+\pi^2/L^2)+o(r).
\end{align*}
For the last line, first extract $4\int|g|^2=4$ exactly.
The remainder in the integral, multiplied by $r^2$, equals
\[
 c_r^2\int_\R r^2(2\cosh(u/r)-2)\e^{-2u^2/r^2}|h(u)|^2\dd u
 \ \longrightarrow\ \pi^2/L^2 .
\]
Indeed the multiplier of $|h(u)|^2$ is bounded by $C u^2$.
This order of operations keeps the normalization error out of
the leading term. The negative first absolute moment is at most
$\sqrt{q(f)}\norm{f'}_2=o(1)$.

Let $f_c$ be the cell averages of $f$, normalized to norm one.
Cell Poincar\'e and normalization give $\norm{f_c-f}_2=O(m/N)$,
hence $\sqrt{q(f_c)}\le\sqrt{q(f)}+O(m/N)$ and $q(f_c)=O(1/N)$.
For $\pi N\le t\le2\pi N$, the alias $u=t-2\pi N$ satisfies
$|\sinc(u/(2N))|\ge2/\pi$. Periodicity and \eqref{cells} thus
bound the contribution of this half-period to $D(c)$ by
$O(Nq(f_c))=O(1)$. On $[0,\pi N]$ put
$V(t)=t/\sinc^2(t/(2N))$. Since $V\le C N$ the square roots of
the $V$-weighted energies of $\widehat f_c$ and $\widehat f$ there
differ by $O(m/\sqrt N)$. As $V(t)\le t+C t^2/N$, the latter energy
is at most the signed first moment plus $o(1)+O(m^2/N)$.
This energy is $O(m)$, so squaring the comparison adds at most
$O(m^{3/2}/\sqrt N+m^2/N)=o(1)$.
Thus
\[
 \limsup\frac{\min D-4m}{r}\le 2L+\pi^2/L^2.
\]
Setting $L=\pi^{2/3}$ minimizes the right side in this
cosine family and proves Theorem~\ref{result}.\nobreak\hfill$\square$

\section{Elementary finite-size estimates}\label{sec:elementary}

We give a second proof of the order of the gap. The lower estimate
propagates small mass across the jump in the symbol by a recurrence
for finite differences. The proof needs no asymptotic spectral
representation and gives an explicit statement for formal checking.

\begin{theorem}\label{main}
For every integer $N\ge16$,
\[
 \frac{\log N}{128N\log 16}
 \ \le\ \pi-\norm{T_N}_{2\to2}
 \ \le\ \frac{36\pi\log N}{N\log 4}.
\]
\end{theorem}

In this section we use unscaled angles and local notation.
For a vector $a\in\C^N$ put
\[
 P(t)=\sum_{j=0}^{N-1}a_j\e^{-ijt},\qquad p(t)=|P(t)|^2,\qquad
 A=\sum_j|a_j|^2,\qquad D=\pi A-a^*(iT_N)a .
\]
As $iT_N$ is Hermitian its quadratic form is real. Termwise integration gives
\begin{equation}\label{mass}
 \int_0^{2\pi} p(t)\dd t=2\pi A,\qquad
 \int_0^{2\pi} t\,p(t)\dd t=2\pi D .
\end{equation}
Indeed $\int_0^{2\pi} t\e^{i(j-k)t}\dd t=2\pi/(i(j-k))$ when
$j\ne k$. In particular $D\ge0$.

\subsection{The finite-difference bound}
Let $L\ge1$ be an integer with $16^L\le N$.
Set $h=1/(32N)$, $d=Lh$, and $\Delta p(t)=p(t)-p(t-h)$.
For integers $j,k\ge0$ consider
\[
 U(j,k)=\int_0^d\Delta^k p(t+2\pi-jh)\dd t .
\]
We have $U(j,k)=U(j+1,k)+U(j,k+1)$. Two sides of the square
$0\le j,k\le L$ admit complementary bounds.

For $L\le j\le 2L$, the interval defining $U(j,0)$ is contained
in $[\pi,2\pi]$, so $0\le U(j,0)\le2D$ by \eqref{mass}.
Taking successive differences gives
$|U(L,k)|\le 2^k\,2D$ for $0\le k\le L$.
On the other side, every frequency $\omega$ of $p$ has $|\omega|<N$,
so each application of $\Delta$ introduces a factor bounded by
$|1-\e^{-i\omega h}|\le 2|\omega h|\le1/16$.
The sum of the absolute values of the Fourier coefficients of $p$
is at most $(\sum|a_j|)^2\le NA$. Consequently
$|U(j,L)|\le d NA\,16^{-L}$ for every $j$.

Expand the recurrence from $(0,0)$ until a path first reaches
$j=L$ or $k=L$. The binary tree has depth at most $2L$ and at most
$4^L$ leaves. By periodicity,
\[
 \int_0^d p(t)\dd t=U(0,0)
 \le 2\cdot 8^L D+4^{-L}d NA .
\]
Multiplication by $d$, using $L8^L\le16^L\le N$ and $L\le4^L$, gives
\[
 d\int_0^d p(t)\dd t\le D/16+d A/32.
\]
Since $d\int_d^{2\pi}p(t)\dd t\le2\pi D$, we get
$2\pi d A\le(2\pi+1/16)D+dA/32$, hence $d A\le2D$.
Choosing $L=\lfloor\log N/\log16\rfloor\ge\log N/(2\log16)$ yields
\begin{equation}\label{lower}
 D\ge \frac{A\log N}{128N\log16}.
\end{equation}

\subsection{A matching example and the operator norm}
For completeness we use the classical power-of-a-geometric-sum
construction in \cite[pp.~216--217]{PL}, with a convenient choice
of integers. Put
\[
 K=\left\lfloor\frac{\log N}{\log4}\right\rfloor+1,\qquad
 M=\lfloor N/K\rfloor,\qquad \alpha=\frac{4\pi}{M},\qquad
 P(t)=\left(\sum_{j=0}^{M-1}\e^{ij(\alpha-t)}\right)^K .
\]
This is an admissible polynomial since $K(M-1)<N$.
Here $K\le N$ follows from $K\le 2^{K-1}\le4^{K-1}\le N$.
By $P(\alpha)=M^K$ and Cauchy--Schwarz, $NA\ge M^{2K}>0$.
If $2\alpha\le t\le2\pi$, then $(t-\alpha)/2$ lies between
$\alpha/2$ and $\pi-\alpha/2$. Consequently
\[
 |1-\e^{i(\alpha-t)}|=2\sin((t-\alpha)/2)
 \ge 2\alpha/\pi=8/M .
\]
The geometric sum has modulus at most $M/4$, so
$p(t)\le M^{2K}/16^K\le A/N$. On the entire period we obtain
$t p(t)\le 2\alpha p(t)+2\pi A/N$, also when the preceding interval
is empty. By \eqref{mass},
\[
 N D\le(8\pi N/M+2\pi)A\le18\pi K A
 \le36\pi A\log N/\log4.
\]
Here $M=\lfloor N/K\rfloor\ge N/(2K)$ and $16^K\ge N^2$. This proves the upper bound on the gap,
since $|a^*(iT_N)a|\le A\norm{T_N}_{2\to2}$.

For the other direction, complex conjugation of $a$ reverses
the sign of $a^* iT_N a$. Thus \eqref{lower} bounds its absolute
value by $c\|a\|^2$ with $c=\pi-(\log N)/(128N\log16)>0$.
Let $H=iT_N$ and $q(v)=v^*Hv$.
Polarization and the parallelogram identity give
\[
 4c\|Ha\|^2=q(ca+Ha)-q(ca-Ha)
 \le 2c(c^2\|a\|^2+\|Ha\|^2).
\]
Hence $\|T_Na\|\le c\|a\|$, proving Theorem~\ref{main}.
\hfill$\square$

\subsection{Verification}
\begingroup\raggedright
The standalone file \texttt{anc/VerifiedOrder.lean} checks Theorem~\ref{main}
with Lean and Mathlib 4.24.0. The final declaration
\texttt{HilbertGap.finite\_Hilbert\_answer} displays the entries
and the supremum over all nonzero complex vectors explicitly.
The lemma \texttt{HilbertGap.nonempty\_gain} verifies that the set
of gains is nonempty and bounded. This file makes no assertion about
an asymptotic equivalent or its constant.\par\endgroup

\subsection{Comparison with analytic propagation of smallness}
The order of the lower bound also follows quickly from a classical
inequality of Kovrijkine \cite[Lemma~1 and (9)]{Kov}. We give the
deduction using the explicit version of Ghobber and Jaming
\cite[Theorem~4.3, (4.32)]{GJ}.
Let $a\ne0$, set $d=(\log N)/(100N)$, $u=Nd$, and suppose
$D<d A/2$. From \eqref{mass} and periodicity,
\[
 \int_0^d p>\pi A,\qquad \int_{-d}^0p\le 2D.
\]
Indeed the mass on $[d,2\pi]$ is at most $2\pi D/d$, and
$[2\pi-d,2\pi]$ lies in $[\pi,2\pi]$. Since $p\le NA$,
we have $u>\pi$.

Apply the cited inequality on $I=[-d,d]$, with $J=[-d,0]$,
to $F(z)=\e^{i(N-1)z/2}P(z)$. Let $b=\max_I|F|$ and let $B$
be the supremum of $|F|$ where $\operatorname{dist}(z,I)<4|I|$.
Centering the frequencies gives $B\le\e^{4u}\sqrt{NA}$, while
$b^2>\pi A/d$. Hence $\log(B/b)\le4u+\tfrac12\log(u/\pi)\le9u/2$.
It follows that
\[
 \pi A<\int_I p
 \le 600^{1+2\log(B/b)/\log2}\int_Jp
 \le \e^{90u}2D
 <u\e^{-10u} A,
\]
a contradiction. In the penultimate step we used
$(9/\log2+1/\pi)\log600<90$.
Thus $\pi-\|T_N\|\ge(\log N)/(200N)$ by the Rayleigh principle.
This deduction improves the explicit elementary lower constant.
It does not determine the leading constant in Theorem~\ref{result}.

\section{Three conjectures}\label{sec:future}
The first problem asks for a rate in a corner limit and is intended
as a moderate extension. The second asks whether the gain in
norm decreases monotonically with dimension; we also include an
exact integer-certified disproof of the stronger complete-monotonicity
assertion for higher differences. The third asks whether sharp jumps
and continuous changes in a potential leave distinct traces in
individual eigenvalue spacings.

Write $K_N=\pi I-iT_N$ and $\Delta_N=\pi-\norm{T_N}$ for $N\ge1$.
The integral for the quadratic form of $K_N$ has weight $\theta$
on $(0,2\pi)$, so $K_N$ is positive definite.

\begin{conjecture}[The opposite corner of the inverse]\label{conj:skew-corner}
Let $R_N=K_N^{-1}$ and $b_N=2\pi(N-1)|(R_N)_{N-1,0}|/(R_N)_{0,0}$.
Then
\[
 b_N=\log N-\log\log N+\log(4\pi^2)+o(1).
\]
\end{conjecture}

B\"ottcher, Fukshansky, Garcia and Maharaj
\cite[Theorem~5.1]{BFGM} give $(R_N)_{0,0}\to \e/(2\pi)$
and $(R_N)_{N-1,0}\to0$. A model for the rate replaces the weight
by $\e^{s\theta}$, $s>0$. Its matrix is proportional to
$((s+i(j-k))^{-1})_{j,k}$, so the Cauchy determinant gives the
corner ratio $s/\sqrt{(N-1)^2+s^2}$. Matching the jump ratio
$\e^{2\pi s}$ to the ratio $2\pi N/s$ of the original weight at
$2\pi^-$ and $s/N$ suggests $2\pi s+\log(2\pi s)=\log(4\pi^2N)$.
The matching scale is heuristic. Replacing $s/N$ by $cs/N$ would
change the predicted constant by $-\log c$. Numerically,
$b_N+\log b_N-\log(4\pi^2N)$ is about $-0.0800$ at $N=512$
and $-0.0289$ at $N=32768$.

\begin{conjecture}[Strict concavity]\label{conj:concavity}
For every integer $N\ge2$,
\[
  2\|T_N\|>\|T_{N-1}\|+\|T_{N+1}\| .
\]
\end{conjecture}

Write $s_N=\|T_N\|$ and $a_N=s_{N+1}-s_N$. If the conjecture
holds then $a_N$ decreases. Averaging these increments on the
two sides of $N$, over intervals of length $\lfloor\delta N\rfloor$
with $0<\delta<1$, would give
\[
 a_N\sim\frac{2}{\pi}\frac{\log N}{N^2}.
\]
Indeed, in units of the right-hand side, Theorem~\ref{result}
makes the forward and backward averages tend to
$1/(1+\delta)$ and $1/(1-\delta)$ respectively. Let $\delta$
decrease to zero. The remainder in the theorem is too large
to obtain the single-step estimate by direct subtraction.
Integer enclosures verify strict concavity for $2\le N\le2048$.

\smallskip
\noindent\textit{Why stop at second differences?}
The stronger assertion that all the signed differences
\[
 B_{N,d}=\sum_{j=0}^d(-1)^j\binom dj\,\Delta_{N+j},
        \qquad N,d\ge1,
\]
are nonnegative fails. Although all $64\,620$ entries with
$N+d\le360$ are positive, there is a negative entry on
$N+d=131\,072$. Here are details of a finite certificate.

Define a linear functional on polynomials by $\mathcal L(t^j)=a_{j+1}$,
so $\mathcal L(t^j(1-t)^b)=B_{j+1,b+1}$. Write $C_k(\cos u)=\cos(ku)$.
For $D=180$ and $m_*=131\,070$ put
\[
 P(t)=D^4+2\sum_{k=1}^{D-1}(D^2-k^2)^2 C_k(1-2t).
\]
Let $\mathcal B_m p(t)=\sum_{j=0}^m p(j/m)\binom mj t^j(1-t)^{m-j}$.
Exact integer arithmetic (implemented in \texttt{anc/moment\_obstruction.py}
and independently rechecked on precomputed directions by
\texttt{anc/certify\_moment.py}) gives
\[
 -1322\cdot10^{-12}
 < \frac{\mathcal L(\mathcal B_{m_*}(P^2))}{P(0)^2}
 < -1321\cdot10^{-12}.
\]
The middle expression is a nonnegative linear combination of
the asserted row of differences. Only $s_1,\ldots,s_{360}$
are needed, since $\mathcal B_m$ preserves the degree bound
$358$ of $P^2$. To compute its coefficients, expand
$p(j/m)$ in the basis $\binom jk$ by forward differences at
zero. The Bernstein average of $\binom jk$ is $\binom mk t^k$.

For clarity, here is the spectral enclosure used in the check.
If $J$ reverses the coordinates then $H=T_NJ$ is real symmetric,
$H^2=-T_N^2$, and $JHJ=-H$. Thus $H$ and $iT_N$ have the same
spectrum, including signs and multiplicities. Interlacing for
$iT_N$ bounds the second largest eigenvalue by $s_{N-1}$. Starting
with $s_1=0$, let $b$ be the preceding upper bound. For a supplied
integer vector $v$ with Rayleigh quotient $r>b$, put
$w=\|Hv-rv\|^2/\|v\|^2$. Then
\[
                 r\le s_N\le r+\frac{w}{r-b}.
\]
Indeed $(s_N-H)(H-b)$, with scalars understood as scalar matrices,
is nonpositive on every eigenspace. Taking the quadratic form
gives $(s_N-r)(r-b)\le w$. Multiplication by the least common
multiple of $1,\ldots,N-1$ permits rational verification without
trusting the numerical generation of $v$. These checks concern
the finite examples only.

For a real potential $V$ on $[0,1]$, put $X_N=\operatorname{diag}(j/N)_{j=0}^{N-1}$ and
$A_N=N(\pi I-iT_N)+mV(X_N)$, with $m=\log N/(2\pi)$.
For the all-ones column $e$, $[X_N,A_N]=-i(ee^*-I)$.
Every unit eigenvector $u$ has $|e^*u|=1$. Taking an off-diagonal
entry in the eigenbasis shows that the eigenvalues are simple and
at least $2$ apart since $\norm{X_N-I/2}\le 1/2$.
Two independent sequences of levels could violate this bound at a
crossing. How do two separated intervals communicate?

\begin{conjecture}[Phase shifts on two separated intervals]\label{conj:skew-phases}
Let $V$ be real, right-continuous and of bounded variation on $[0,1]$.
On $(0,1)$ put $W(x)=1/(x(1-x))$ and $U=V+W$. Fix $E$ such that
$\{U<E\}=I_1\cup I_2$, where $I_j=(a_j,b_j)$ and
$0<a_1<b_1<a_2<b_2<1$. Suppose $V$ is smooth off a compact set
$K\subset I_1\cup I_2$, both one-sided values of $U$ on $K$ are
uniformly below $E$, and the four endpoints are the only roots of
$U=E$, all simple. At these roots put
\[
 g(x)=\frac1{2\pi}\operatorname{pv}\!\int_0^1
       \frac{\log(2\pi/|E-U(t)|)}{x-t}\dd t .
\]
With $\ell_j=b_j-a_j$, define
\begin{align*}
 \theta_j(s)={}&s\ell_j+m\int_{I_j}(E-U)\dd x+
 \frac{\log m}{2\pi}\int_{I_j} W\dd x+g(a_j)-g(b_j)\\
 &+\frac1{4\pi}\sum_{x\in I_j}
      \log^2\!\left(\frac{E-U(x+)}{E-U(x-)}\right),
\end{align*}
where the sum runs over jumps. It converges absolutely by bounded
variation and the positive lower bound on both one-sided values
of $E-U$ at all jumps. Locally on the real line, the eigenvalues
of $A_N-mEI$ and the real zeros in $s$ of
\[
 \cos\frac{\theta_1(s)+\theta_2(s)}2+
 \sqrt{\frac{(a_2-b_1)(b_2-a_1)}{(a_2-a_1)(b_2-b_1)}}\,
 \cos\frac{\theta_1(s)-\theta_2(s)}2=0
\]
agree to $o(1)$. That is, every point of either set in any fixed bounded
window lies within $o(1)$ of the other set, uniformly in that window.
\end{conjecture}

The coefficient of the second cosine is forced in a transport model.
For $-i\partial_x$ on the two intervals, write $F(b)=SF(a)$ with $S$
unitary and $F(a)=(F(a_1),F(a_2))^t$, and similarly for $b$.
Integration by parts gives the boundary form
$S^*\operatorname{diag}(b_j)S-\operatorname{diag}(a_j)$ in the
commutator with multiplication by $x$. If this form has rank one,
as the finite commutator suggests, setting its determinant to zero
gives exactly the displayed square root for $|S_{11}|$.
The phases of $S$ remain undetermined.

For one jump of $E-U$ from $p$ to $q$, consider the local equation
$\Pi_+(-i\partial_y-v)F=0$, where $\Pi_+$ projects onto positive
frequencies on $\mathbb R$, $F=\Pi_+F$, and $v$ equals $p$ for
$y<0$ and $q$ for $y>0$. Factoring $(t-p)/(t-q)$ on the excluded
half-line gives a scattering solution with transmission phase
\[
 -\frac1{2\pi}\int_{-\infty}^0
 \log\frac{t-p}{t-q}\left(\frac1{t-q}-\frac1{t-p}\right)\dd t
 =\frac{\log^2(q/p)}{4\pi}.
\]
The mass estimate in this paper cannot justify matching this solution to
the two ends of an interval. Smoothing a jump before taking the limit
even removes its proposed contribution. The formula would mean that no
further phase is needed for continuous singular variation. A discrepancy
between spectra with the same endpoints and displayed phases would
exhibit an additional dependence on the interior profile.

\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, literature
search, counterexample tests, and preparation of the text.
The author assumes responsibility for the statements and proofs.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{PL} E.~Preissmann and O.~L\'ev\^eque,
\href{https://msp.org/pjm/2013/265-1/pjm-v265-n1-p09-p.pdf\#page=4}{On generalized weighted Hilbert matrices},
\emph{Pacific Journal of Mathematics} \textbf{265} (2013), 199--219.
\bibitem{MO} E.~Preissmann,
\href{https://mathoverflow.net/questions/125376/spectral-norm-for-a-truncated-hilbert-matrix}{Spectral norm for a truncated Hilbert matrix},
MathOverflow, question 125376 (23 March 2013).
\bibitem{Costabel}
M.~Costabel,
\href{https://arxiv.org/abs/2303.13693}{Convergence of a simple discretization of the finite Hilbert transformation},
arXiv:2303.13693 (2023).

\bibitem{GJ}
S.~Ghobber and P.~Jaming,
\href{https://arxiv.org/pdf/1205.2268\#page=15}{The Logvinenko--Sereda theorem for the Fourier--Bessel transform},
\emph{Integral Transforms Spec. Funct.} \textbf{24} (2013), 470--484; arXiv:1205.2268.

\bibitem{Kov}
O.~Kovrijkine,
\href{https://arxiv.org/abs/math/0012186}{Some results related to the Logvinenko--Sereda theorem},
\emph{Proc. Amer. Math. Soc.} \textbf{129} (2001), 3037--3047.

\bibitem{RU}
S.~Richard and T.~Umeda,
\href{https://arxiv.org/abs/1909.01712}{On some integral operators appearing in scattering theory, and their resolutions},
arXiv:1909.01712 (2019).

\bibitem{BFGM}
A.~B\"ottcher, L.~Fukshansky, S.~R.~Garcia and H.~Maharaj,
\href{https://doi.org/10.1016/j.jfa.2014.10.023}{Toeplitz determinants with perturbations in the corners},
\emph{J. Funct. Anal.} \textbf{268} (2015), 171--193.

\bibitem{Chen}
Y.~Chen,
\href{https://github.com/yxchen-leo/skew-hilbert-norm}{The sharp norm deficit of the finite skew Hilbert matrix},
Palomar Registry \texttt{PALOMAR-2026-12-18-000182} (December 2026).
\end{thebibliography}
\end{document}